\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\tL}{\widetilde{\mathcal{L}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spn}{\operatorname{span}}

\begin{document}

\hypersetup{pdftitle={t to the power log t is transcendental for almost all integers t},pdfauthor={Shawn Krisman}}
\title[$t^{\log t}$ for almost all integers]{$t^{\log t}$ is transcendental\\ for almost all integers $t$}

\author{Shawn Krisman}

\subjclass[2020]{Primary 11J81; Secondary 11J86, 11B75, 11N25}
\keywords{six exponentials theorem, linear forms in logarithms, multiplicative Sidon sets, transcendence, $\alpha^{\log\alpha}$}

\begin{abstract}
Let $\tL=\Qbar+\Qbar\cL$ be the $\Qbar$-vector space spanned by $1$ and the logarithms of nonzero algebraic numbers. We
prove that
\[
\#\{2\le t\le X:\ (\log t)^2\in\tL\}\le\pi(X)+O(X^{3/4}).
\]
Hence $t^{\log t}=e^{(\log t)^2}$ is transcendental for all integers $t\ge2$ outside a set of density zero, and no
relation $(\log t-B)(\log t-A)=C'+\gamma\nu$ with $A,B,C',\gamma$ algebraic and $\nu$ a logarithm of an algebraic number
holds outside that set. The proof uses Roy's strong six exponentials theorem only through configurations of exponent
vectors in dimensions $2$ and $3$, where it makes the primitive exceptional integers a multiplicative Sidon set, and then
Erd\H{o}s's bound for such sets. The prime numbers show that the bound $\pi(X)$ is the limit of the method. We also show that the configurations of exponent
vectors allowed by the strong six exponentials theorem can be much larger than in dimensions $2$ and $3$: there are
such sets of $2^r$ points in $\PP^{n-1}$ with $n=1+r(r+1)/2$. No individual number such as $2^{\log2}$ is decided.
\end{abstract}

\maketitle

\section{Introduction}

Let $\cL=\{\lambda\in\CC:e^\lambda\in\Qbar^\times\}$ be the set of logarithms of nonzero algebraic numbers, and let
\[
\tL=\Qbar+\Qbar\cL
\]
be the $\Qbar$-vector space spanned by $1$ and $\cL$; its elements are the \emph{linear forms in logarithms} of Roy
\cite{Roy92}. For an integer $t\ge2$, $\log t$ denotes the real logarithm.

Whether $2^{\log 2}=e^{(\log2)^2}$, or more generally $\alpha^{\log\alpha}$, is transcendental is open; Waldschmidt lists
it as a consequence of the strong five exponentials conjecture \cite[\S3, after Conj.~3.5]{WODP}. Diaz conjectured
that $\lambda^2\notin\tL$ for every $\lambda\in\tL\setminus\Qbar$ (Conjecture (P3) of \cite[\S1]{Di07}, a consequence of
the strong four exponentials conjecture) and remarked that he knew no $\lambda$ for which this is proved \cite[\S1]{Di07}. We show that the conjecture holds for $\lambda=\log t$ for almost
all integers $t$.

\begin{theorem}\label{thm:main}
For $X\ge2$,
\[
E(X):=\#\{2\le t\le X:\ (\log t)^2\in\tL\}\le\pi(X)+O(X^{3/4}).
\]
\end{theorem}

The theorem is unconditional. Its inputs are Roy's strong six exponentials theorem \cite[Cor.~2]{Roy92},
Baker's theorem \cite{Ba66} and Erd\H{o}s's bound for multiplicative Sidon sets \cite{Erd38}. With Erd\H{o}s's later
sharpening \cite{Erd69}, \cite[(4)]{Erd69b} the error term becomes $O(X^{3/4}(\log X)^{-3/2})$ (Remark~\ref{rem:error}).

\begin{corollary}\label{cor:main}
Let $\mathcal E\subset\ZZ_{\ge2}$ be the set of $t$ with $(\log t)^2\in\tL$, so that
$\#(\mathcal E\cap[2,X])\le(1+o(1))X/\log X$. For every integer $t\ge2$ with $t\notin\mathcal E$:
\begin{enumerate}
\item $t^{\log t}=e^{(\log t)^2}$ is transcendental;
\item $e^{(\log t)^2/\gamma}\notin\Qbar^\times e^{\beta+\delta\log t}$ for all $\gamma\in\Qbar^\times$ and
$\beta,\delta\in\Qbar$;
\item there are no $A,B,C',\gamma\in\Qbar$ and $\nu\in\cL$ with $(\log t-B)(\log t-A)=C'+\gamma\nu$.
\end{enumerate}
\end{corollary}

\begin{proof}
If $t^{\log t}=\alpha\in\Qbar$, then $\alpha\ne0$ and $(\log t)^2\in\cL$. If $e^{\lambda^2/\gamma}=\alpha e^{\beta+\delta\lambda}$ with
$\lambda=\log t$, then $\lambda^2/\gamma-\beta-\delta\lambda\in\cL$, so $\lambda^2\in\tL$. In (3),
$\lambda^2=C'-AB+(A+B)\lambda+\gamma\nu\in\tL$. In each case $t\in\mathcal E$. The bound on $\mathcal E$ is
Theorem~\ref{thm:main} with the prime number theorem.
\end{proof}

In (3) the exceptional set $\mathcal E$ does not depend on $A,B,C',\gamma,\nu$: the relation fails off $\mathcal E$ for all
admissible constants at once, and $\nu$ is not restricted in height. The hypothesis that the constants are algebraic
cannot be dropped: with complex constants, (3) holds at every $t$ (take $\nu=\log2$ and
$\gamma=((\log t-B)(\log t-A)-C')/\log2$).

\subsection*{The method}
Write $\log t=\sum_ia_i\log p_i$ with the exponent vector $a(t)\in\ZZ_{\ge0}^n$. The strong six exponentials theorem,
together with Baker's theorem, puts linear-algebra constraints on the set of exponent rays $[a]$ with
$\lambda_a^2\in\tL$ (Section~\ref{sec:consistency}): no three of them lie in a plane, and no four in a three-dimensional
subspace. These two facts say exactly that the integers with primitive exponent vector and $(\log t)^2\in\tL$ form a
multiplicative Sidon set: all products $t_it_j$ are distinct (Section~\ref{sec:proof}). Erd\H{o}s \cite{Erd38} proved
that such a set in $[1,X]$ has at most $\pi(X)+O(X^{3/4})$ elements.

The primes themselves are compatible with all the constraints the method can see (Section~\ref{sec:limits}), so $\pi(X)$
is the limit of the method: an improvement has to use more than these constraints, for instance information about
individual numbers such as $p^{\log p}$. In
dimension $\ge4$ the constraints allow much larger configurations: Proposition~\ref{prop:toric} gives $2^r$ admissible
rays in dimension $1+r(r+1)/2$. This is why the proof counts through the multiplicative structure of the integers rather
than by bounding the number of exceptional rays among $y$-smooth integers.

\subsection*{Related work}
The six exponentials theorem was stated explicitly and proved independently by Lang \cite[Ch.~II]{Lan66} (see also
\cite{Lan66b}) and Ramachandra \cite{Ram68}; for its earlier history see \cite[\S1.3]{W00}. Roy \cite{Roy92} proved the
strong form used here, after Waldschmidt's version with coefficients in $\Qbar+\cL$ \cite[Cor.~2.1]{W88}; see
\cite[\S\S1.3, 11.6]{W00}.

The six exponentials theorem already says something about infinitely many integers at once: if $\beta$ is irrational,
then the integers $t\ge2$ with $t^\beta$ algebraic generate a multiplicative group of rank at most $2$, and of the numbers
$2^\pi,3^\pi,5^\pi,\dots$ at most two are algebraic \cite[Cor.~1, Cor.~3]{Lan66b}. There the exponent $\beta$ is fixed;
in $t^{\log t}$ it moves with $t$.

The consequences of the strong six exponentials theorem that we know of are statements about a fixed small number of
numbers. The closest to ours is Waldschmidt's \cite[Cor.~2.4]{Wa05var}, restated by Diaz \cite[Cor.~2\,(P),
point~1]{Di07}: if $\lambda_1,\lambda_2,\lambda_3\in\tL\setminus\Qbar$ and $1,\lambda_2,\lambda_3$ are linearly
independent over $\Qbar$, then $\lambda_1\lambda_2$ and $\lambda_1\lambda_3$ do not both lie in $\tL$. Lemma~\ref{lem:roy}
below is this corollary written in our notation, with Waldschmidt's proof. With $\lambda_1=\lambda_2=\log s$,
$\lambda_3=\log t$ and $(\log st)^2=(\log s)^2+2\log s\log t+(\log t)^2$, it shows that $(\log s)^2$, $(\log t)^2$ and
$(\log st)^2$ do not all lie in $\tL$ when $s,t\ge2$ are multiplicatively independent integers; this is the
dimension-$2$ case of Lemma~\ref{lem:small} for three integers. The dimension-$3$ case and the passage to a count over all
integers do not appear in \cite{Wa05var} or \cite{Di07}.

Counts of exceptions along an integer parameter, obtained by combining the six exponentials theorem with a combinatorial
lemma, are also known for the numbers $2^{\pi^k}$. By the six exponentials theorem one of $2^\pi,2^{\pi^2},2^{\pi^3}$ is
transcendental. As reported in Waldschmidt's survey \cite[\S4(a)]{W13}, Srinivasan \cite{Sri74,Sri79} showed that at
most $O(\sqrt N)$ of the numbers $2^{\pi^k}$, $1\le k\le N$, are algebraic, and the implied constant was bounded by $2$ by
Ramachandra and Srinivasan \cite{RS83} and by $\sqrt2$ by Balasubramanian and Ramachandra \cite{BR82} (announced in
\cite[\S2]{RS83}). In \cite[\S2]{RS83} the six exponentials theorem shows that every nonzero difference occurs at most
twice among the exceptional exponents $k$, and an elementary counting lemma gives the bound. Our argument has the same
structure: a transcendence theorem forces a Sidon-type property of the exceptional set, and an extremal bound for such
sets finishes the proof; here the property is multiplicative and the bound is Erd\H{o}s's. We could not find
Theorem~\ref{thm:main}, or a density statement for $t^{\log t}$, in the sources we checked.

\section{The inputs}\label{sec:inputs}

\begin{theorem}[Roy {\cite[Cor.~2]{Roy92}}; see {\cite[Cor.~11.16]{W00}}]\label{thm:roy}
Let $M$ be a $2\times3$ matrix with entries in $\tL$. If the rows of $M$ are linearly independent over $\Qbar$ and the
columns of $M$ are linearly independent over $\Qbar$, then $M$ has rank $2$.
\end{theorem}

Equivalently \cite[p.~23]{Roy92}: if $x_1,x_2\in\CC$ and $y_1,y_2,y_3\in\CC$ are each linearly independent over
$\Qbar$, then one of the six products $x_iy_j$ is not in $\tL$. Waldschmidt's earlier form \cite[Cor.~2.1]{W88}, for
matrices with entries in $\Qbar+\cL$, does not suffice below: the hypothesis $(\log t)^2\in\tL$ of
Theorem~\ref{thm:main} puts the entries $\lambda_v\lambda_u$ of the matrix in the proof of Lemma~\ref{lem:roy} in $\tL$,
not in $\Qbar+\cL$.

\begin{theorem}[Baker \cite{Ba66}]\label{thm:baker}
If $\lambda_1,\dots,\lambda_n\in\cL$ are linearly independent over $\QQ$, then $1,\lambda_1,\dots,\lambda_n$ are linearly
independent over $\Qbar$.
\end{theorem}

\begin{theorem}[Erd\H{o}s {\cite[\S2]{Erd38}}]\label{thm:erdos}
If $a_1<\dots<a_k\le X$ are positive integers such that the products $a_ia_j$ are pairwise distinct, then
$k\le\pi(X)+O(X^{3/4})$.
\end{theorem}

Erd\H{o}s calls such sequences $B$ sequences: ``the product of any two of their members is different''
\cite[Introduction]{Erd38}. He later improved the error term to $O(X^{3/4}(\log X)^{-3/2})$ \cite{Erd69}, which matches
the lower bound of \cite[\S2]{Erd38}, so that the maximum of $k$ is
\[
\pi(X)+\Theta\bigl(X^{3/4}(\log X)^{-3/2}\bigr);
\]
see \cite[(4)]{Erd69b}, where this is stated with references to \cite{Erd38,Erd69}, and \cite[(1.1)]{LP18}. We apply
Theorem~\ref{thm:erdos} to a set with the strongest property: $t_1t_2=t_3t_4$ implies $\{t_1,t_2\}=\{t_3,t_4\}$ as
multisets, so the result applies whether or not products $a_i^2$ are counted.

\section{Consistent configurations}\label{sec:consistency}

Fix $n\ge1$ and $\ell_1,\dots,\ell_n\in\cL$ linearly independent over $\QQ$; in Section~\ref{sec:proof} and
Corollary~\ref{cor:explicit}, $\ell_i=\log p_i$ with $p_1,\dots,p_n$ the first $n$ primes, which are linearly independent
over $\QQ$ by unique factorisation. Put $W=\Qbar^n$ and, for $v\in W$, $\lambda_v=\sum_iv_i\ell_i$. By
Theorem~\ref{thm:baker}
\begin{equation}\label{eq:baker}
\alpha+\lambda_v=0\ \text{ with }\alpha\in\Qbar,\ v\in W\quad\Longrightarrow\quad\alpha=0,\ v=0.
\end{equation}

Let $\Sym_n$ be the space of symmetric $n\times n$ matrices over $\Qbar$. For $v,u\in W$ put
$v\circ u=\frac12(vu^{\mathsf T}+uv^{\mathsf T})$, and for a subspace $U\subset W$ put $v\circ U=\{v\circ u:u\in U\}$. The
linear map $\Lambda:\Sym_n\to\CC$, $\Lambda(B)=\ell^{\mathsf T}B\ell$, satisfies $\Lambda(v\circ u)=\lambda_v\lambda_u$.
Let
\[
R=\Lambda^{-1}(\tL)\subset\Sym_n,
\]
a $\Qbar$-subspace.

\begin{definition}
A subspace $S\subset\Sym_n$ is \emph{consistent} if it contains no $v\circ U$ with $v\ne0$ and $\dim U=2$. A finite set
$T\subset\PP(W)$ is consistent if $S_T=\spn\{v\circ v:[v]\in T\}$ is consistent, and
$c(n)=\sup\{|T|:T\subset\PP^{n-1}(\Qbar)\text{ consistent}\}$.
\end{definition}

For $v\ne0$ put $K_S(v)=\{u\in W:v\circ u\in S\}$. Then $S$ is consistent if and only if $\dim K_S(v)\le1$ for every
$v\ne0$. Subspaces of consistent subspaces, and subsets of consistent sets, are consistent.

\begin{lemma}\label{lem:roy}
$R$ is consistent.
\end{lemma}

This is Waldschmidt's \cite[Cor.~2.4]{Wa05var} applied to $\lambda_v,\lambda_{u_1},\lambda_{u_2}$; we include the
proof, which is his.

\begin{proof}
Suppose $v\ne0$ and $u_1,u_2$ are linearly independent with $v\circ u_1,v\circ u_2\in R$, that is,
$\lambda_v\lambda_{u_1},\lambda_v\lambda_{u_2}\in\tL$. Consider
\[
M=\begin{pmatrix}1&\lambda_{u_1}&\lambda_{u_2}\\ \lambda_v&\lambda_v\lambda_{u_1}&\lambda_v\lambda_{u_2}\end{pmatrix}.
\]
Its entries lie in $\tL$, since $\lambda_u\in\Qbar\cL$, and it has rank $1$. If $\alpha$ times the first row plus $\beta$
times the second vanishes, then $\alpha+\beta\lambda_v=0$, so $\beta=0$ by \eqref{eq:baker} (as $v\ne0$), and then
$\alpha=0$. If $\alpha+\beta\lambda_{u_1}+\gamma\lambda_{u_2}=0$, then $\alpha+\lambda_{\beta u_1+\gamma u_2}=0$, so
$\beta u_1+\gamma u_2=0$ and $\alpha=0$ by \eqref{eq:baker}, whence $\beta=\gamma=0$. The columns of $M$ are the products
of $(1,\lambda_v)^{\mathsf T}$ with $1,\lambda_{u_1},\lambda_{u_2}$, so they are independent too. This contradicts
Theorem~\ref{thm:roy}.
\end{proof}

Consequently every finite subset of
\[
Z=\{[v]\in\PP(W):\lambda_v^2\in\tL\}
\]
is consistent, because $S_T\subset R$ for $T\subset Z$.

\begin{lemma}[Consistency is intrinsic]\label{lem:intrinsic}
Let $W'\subset W$ be a subspace and $S\subset\Sym^2W':=\spn\{v\circ u:v,u\in W'\}$. If $v\ne0$ and $\dim K_S(v)\ge1$,
then $v\in W'$ and $K_S(v)\subset W'$.
\end{lemma}

\begin{proof}
A change of basis $P$ of $W$ acts by $B\mapsto PBP^{\mathsf T}$ and respects $\circ$, so we may assume
$W'=\spn(e_1,\dots,e_m)$; then $S$ consists of matrices supported on the upper left $m\times m$ block. Let $u\in K_S(v)$,
so $v_iu_j+u_iv_j=0$ whenever $i>m$ or $j>m$. If $v_i\ne0$ for some $i>m$, then taking $j=i$ gives $u_i=0$, and then
$v_iu_j=-u_iv_j=0$ for all $j$, so $u=0$. Hence if $K_S(v)\neq0$, then $v\in W'$. In that case pick $j\le m$ with
$v_j\ne0$; for $i>m$ we get $u_iv_j=-v_iu_j=0$, so $u\in W'$.
\end{proof}

In particular $c(n)$ is nondecreasing in $n$, and the consistency of a set of points depends only on the points, not on
the ambient space.

\begin{lemma}\label{lem:small}
Let $T$ be a consistent set.
\begin{enumerate}
\item No three points of $T$ lie on a projective line.
\item No four points of $T$ lie in a projective plane.
\end{enumerate}
Hence $c(2)=2$ and $c(3)=3$.
\end{lemma}

\begin{proof}
(1) Let $[w_1],[w_2],[w_3]$ be distinct points of $\PP(W')$, $\dim W'=2$. In a basis of $W'$, write $w_i=(1,s_i)$ or
$(0,1)$; the matrices $w_iw_i^{\mathsf T}$ are linearly independent (Vandermonde), so they span $\Sym^2W'$, which contains
$w_1\circ W'$.

(2) Let $[w_1],\dots,[w_4]$ be distinct points of $\PP(W')$, $\dim W'\le3$. By (1) we may assume that $\dim W'=3$ and
that no three are collinear. Then $w_1,w_2,w_3$ is a basis of $W'$ and $w_4=aw_1+bw_2+cw_3$ with $abc\ne0$; replacing
$w_1,w_2,w_3$ by $aw_1,bw_2,cw_3$ (the same points), in this basis the points are $e_1,e_2,e_3$ and $(1,1,1)$. The span
of $e_1e_1^{\mathsf T},e_2e_2^{\mathsf T},e_3e_3^{\mathsf T}$ and the all-ones matrix is
\[
S_4=\{B\in\Sym_3:B_{12}=B_{13}=B_{23}\}.
\]
Take $v=(0,1,1)$. For $u\in\Qbar^3$ the off-diagonal entries of $v\circ u$ are $\frac12u_1$, $\frac12u_1$ and
$\frac12(u_2+u_3)$, so $v\circ u\in S_4$ for all $u$ in the plane $U=\{u_1=u_2+u_3\}$. Thus $S_4\supset v\circ U$ with
$\dim U=2$.

For the values of $c$: frames are consistent (Lemma~\ref{lem:frame}), so $c(n)\ge n$, and (1), (2) give the upper
bounds for $n=2,3$.
\end{proof}

The proof of (2) is the general one in coordinates: four points in general position in $\PP^2$ lie on a pencil of
conics, the pencil contains a singular member, and its vertex $v$ gives $v\circ U\subset S$ with $\dim U=2$.

\begin{corollary}\label{cor:explicit}
At least one of the numbers $(\log2)^2,(\log3)^2,(\log6)^2$, and at least one of the numbers
$(\log2)^2,(\log3)^2,(\log5)^2,(\log30)^2$, is not in $\tL$. In particular one of $2^{\log2},3^{\log3},6^{\log6}$ and one
of $2^{\log2},3^{\log3},5^{\log5},30^{\log30}$ is transcendental.
\end{corollary}

\begin{proof}
Take $\ell=(\log2,\log3,\log5)$. The exponent vectors are $e_1,e_2,e_1+e_2$ (three points on a line) and
$e_1,e_2,e_3,e_1+e_2+e_3$ (four points in a plane). If all numbers in one group were in $\tL$, these points would lie in $Z$, so they would form a consistent set by
Lemma~\ref{lem:roy}, against Lemma~\ref{lem:small}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $X\ge2$ and $n=\pi(X)$. For $1\le t\le X$ let $a(t)\in\ZZ_{\ge0}^n$ be its exponent vector, so that
$\log t=\lambda_{a(t)}$. Call $t\ge2$ \emph{exceptional} if $(\log t)^2\in\tL$, that is, $[a(t)]\in Z$. This is a property of
the ray, since $\lambda_{ka}^2=k^2\lambda_a^2$. Call $t$ \emph{primitive} if the gcd of the entries of $a(t)$ is $1$, and
let $F_0$ be the set of primitive exceptional $t\le X$. Two distinct primitive vectors in $\ZZ_{\ge0}^n\setminus\{0\}$ are
not proportional over $\Qbar$ (a proportionality factor would be a positive rational, hence $1$), so distinct elements of
$F_0$ give distinct points of $Z$.

\begin{lemma}\label{lem:sidon}
If $t_1,t_2,t_3,t_4\in F_0$ and $t_1t_2=t_3t_4$, then $\{t_1,t_2\}=\{t_3,t_4\}$ as multisets.
\end{lemma}

\begin{proof}
If the two sides share an element, cancelling it gives the claim. So assume $\{t_1,t_2\}\cap\{t_3,t_4\}=\emptyset$ and
write $a_i=a(t_i)$. If $t_1=t_2$ and $t_3=t_4$, then $t_1=t_3$, which is excluded. If $t_1=t_2$ and $t_3\ne t_4$, then
$2a_1=a_3+a_4$, so the three distinct points $[a_1],[a_3],[a_4]$ of $Z$ lie on a line, against
Lemma~\ref{lem:small}(1). (The case $t_3=t_4$, $t_1\ne t_2$ is symmetric.) Otherwise the four points $[a_i]$ are
distinct and $a_1+a_2=a_3+a_4$, so they lie in a projective plane, against Lemma~\ref{lem:small}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:sidon} the products $t_it_j$ of elements of $F_0\subset[2,X]$ are pairwise distinct, so
$|F_0|\le\pi(X)+O(X^{3/4})$ by Theorem~\ref{thm:erdos}. An exceptional $t\le X$ that is not primitive is a perfect power
$t_0^k$ with $k\ge2$, and there are at most $\sum_{2\le k\le\log_2X}X^{1/k}=O(\sqrt X)$ of these. Hence
$E(X)\le\pi(X)+O(X^{3/4})$.
\end{proof}

\begin{remark}\label{rem:error}
With the upper bound of \cite{Erd69} (see \cite[(4)]{Erd69b}) in place of Theorem~\ref{thm:erdos}, the same proof gives
$E(X)\le\pi(X)+O(X^{3/4}(\log X)^{-3/2})$, since the perfect powers contribute only $O(\sqrt X)$.
\end{remark}

\begin{remark}
Only Lemma~\ref{lem:small}, that is, consistency in dimensions $2$ and $3$, enters the proof. Part (1) alone does not
give a bound $\pi(X)+o(\pi(X))$. It says that no three elements of $F_0$ have linearly dependent exponent vectors, and the
integers $pq\le X$ with primes $p<q$, of which there are $\asymp X\log\log X/\log X$, have this property. Indeed, in a
relation $\alpha a_1+\beta a_2+\gamma a_3=0$ between the exponent vectors of three of them, a prime dividing only one of
the three forces its coefficient to vanish, and then the other two vanish because two distinct such vectors are not
proportional; if there is no such prime, the three integers are $pq,qr,pr$, whose exponent vectors are linearly
independent (the determinant is $2$).
\end{remark}

\begin{remark}\label{rem:branch}
The same bound holds for the other branches of the logarithm: for a fixed integer $k\ne0$,
\[
\#\{2\le t\le X:\ (\log t+2\pi ik)^2\in\tL\}\le\pi(X)+O(X^{3/4}).
\]
To see this, apply Section~\ref{sec:consistency} to the $n+1$ logarithms $2\pi i,\log p_1,\dots,\log p_n$, which are
linearly independent over $\QQ$ (compare real and imaginary parts), and to the vectors $b(t)=(k,a(t))\in\ZZ^{n+1}$, so
that $\log t+2\pi ik=\lambda_{b(t)}$. Since $k\ne0$, distinct $t$ give non-proportional vectors $b(t)$, so no reduction
to primitive vectors is needed, and $t_1t_2=t_3t_4$ gives $b(t_1)+b(t_2)=b(t_3)+b(t_4)$. The proof of
Lemma~\ref{lem:sidon}, with $b$ in place of $a$, shows that the set of all such $t\le X$ is a multiplicative Sidon set,
and Theorem~\ref{thm:erdos} applies.
\end{remark}

\section{What the method cannot do}\label{sec:limits}

\begin{lemma}\label{lem:frame}
If $w_1,\dots,w_m\in W$ are linearly independent, then the set $\{[w_1],\dots,[w_m]\}$ is consistent.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:intrinsic} and a change of basis we may assume $w_i=e_i$ and $m=n$, so $S$ is the space of diagonal
matrices. Let $v\ne0$ and $u\in K_S(v)$, so $v_iu_j+u_iv_j=0$ for $i\ne j$. Fix $i$ with $v_i\ne0$. Then
$u_j=-u_iv_j/v_i$ for every $j\ne i$, so $u$ is determined by $u_i$ and $\dim K_S(v)\le1$.
\end{proof}

Applied to the coordinate rays, Lemma~\ref{lem:frame} says that the configuration in which every prime is exceptional,
$(\log p)^2\in\tL$ for all $p\le X$, satisfies every constraint that Lemma~\ref{lem:roy} and linear algebra impose. So no
argument that uses only the consistency of the exceptional rays can give a bound below $\pi(X)$, and
Theorem~\ref{thm:main} is sharp for this method up to the error term. A bound $o(\pi(X))$ needs input beyond the
consistency of the exceptional rays, for instance information about the individual numbers $p^{\log p}$.

The method decides no individual instance: $2^{\log2}$, $\alpha^{\log\alpha}$ and $e^{\pi^2}$ remain open. The same holds
for products. In $\Sym_2$, with $\ell=(\log2,\log3)$, consider the involution $\sigma(i,j)=(j,i)$ and
\[
S_\sigma=\spn\{u\circ\sigma(u):u\in\Qbar^2\}=\Bigl\{\begin{pmatrix}a&b\\b&a\end{pmatrix}\Bigr\}.
\]
If $v\circ e_1,v\circ e_2\in S_\sigma$, then the diagonal entries give $v_1=0$ and $v_2=0$; so $S_\sigma$ is consistent,
and by Lemma~\ref{lem:intrinsic} it is consistent in every $\Sym_n$. It contains $e_1\circ e_2$, $(1,1)\circ(1,1)$ and
$(1,-1)\circ(1,-1)$. Thus the relations
\[
\log2\cdot\log3\in\tL,\qquad(\log6)^2\in\tL,\qquad(\log(2/3))^2\in\tL,
\]
and more generally $\log(2^i3^j)\log(2^j3^i)\in\tL$ for all $i,j$, are jointly compatible with Lemma~\ref{lem:roy}:
strong six exponentials and Baker, used through $\Qbar$-linear relations among the products $\lambda_u\lambda_w$, cannot
exclude any of them. (By Corollary~\ref{cor:explicit} one of $(\log2)^2,(\log3)^2,(\log6)^2$ is not in $\tL$; consistently,
$e_1\circ e_1\notin S_\sigma$.)

\section{Large consistent configurations}\label{sec:toric}

Lemma~\ref{lem:small} bounds consistent sets in dimensions $2$ and $3$. In higher dimension they can be large. We include
this to explain why the proof of Theorem~\ref{thm:main} does not proceed by bounding $c(n)$: among $y$-smooth integers
$t\le X$, a bound of the form $c(\pi(y))\log_2X$ for the number of exceptional $t$ is useless once
$y\ge(\log X)^{2+\varepsilon}$, by the following result.

\begin{proposition}\label{prop:toric}
For $r\ge1$ let $n_r=1+r(r+1)/2$ and let $T_r\subset\PP^{n_r-1}(\QQ)$ be the set of $2^r$ points
\[
\bigl(1,\ (x_i)_{1\le i\le r},\ (x_ix_j)_{1\le i<j\le r}\bigr),\qquad x\in\{\pm1\}^r.
\]
Then $T_r$ is consistent. Hence $c(n)\ge2^{\lfloor(\sqrt{8n-7}-1)/2\rfloor}$ for all $n\ge1$, and $c(n)$ is not bounded by
any polynomial in $n$.
\end{proposition}

The $2^r$ points are distinct, since their coordinates $x_i$ differ. The bound follows from the first statement because
$8n_r-7=(2r+1)^2$ and $c$ is nondecreasing. The proof of consistency uses an exhaustive computer check for $2\le r\le5$;
the cases $r\ge6$ are reduced to $r=5$ by hand.

\subsection*{Hankel structure}
Let $\cA\subset\FF_2^r$ contain $0$, let $W=\Qbar^{\cA}$, and for $x\in\FF_2^r$ let $t_x=(\chi_x(a))_{a\in\cA}$ with
$\chi_x(a)=(-1)^{x\cdot a}$, and put $T_\cA=\{[t_x]:x\in\FF_2^r\}$. For $\cA_r=\{S\subset\{1,\dots,r\}:|S|\le2\}$ (subsets
as vectors) the points of $T_{\cA_r}$ are the $2^r$ points of $T_r$.

\begin{lemma}\label{lem:hankel}
$S_{T_\cA}=\spn\{t_xt_x^{\mathsf T}\}$ is the space $H_\cA$ of symmetric $\cA\times\cA$ matrices whose $(a,b)$ entry depends
only on $a+b$.
\end{lemma}

\begin{proof}
$t_xt_x^{\mathsf T}=[\chi_x(a+b)]_{a,b}$. Every $B\in H_\cA$ has the form $[f(a+b)]$ for a function $f$ on $\FF_2^r$, and
the characters span all such functions.
\end{proof}

\subsection*{Reduction to a graph}
Fix $v\ne0$, let $P=\supp v$ and $Y=\cA\setminus P$, and let $K(v)=\{u:v\circ u\in H_\cA\}$. On the diagonal class
$a+b=0$ the condition says $v_au_a=c$ is constant. If $Y=\emptyset$, then $u_a=c/v_a$ and $\dim K(v)\le1$. If
$Y\ne\emptyset$, then $c=0$ and $u$ vanishes on $P$; the $(a,b)$ entry of $v\circ u$ is $\frac12v_au_b$ for $a\in P$,
$b\in Y$, and $0$ when $a,b$ are on the same side. Group the unordered pairs $\{a,b\}$, $a\ne b$, into classes by $a+b$,
and call a pair \emph{cross} if it meets both $P$ and $Y$. If a class contains a pair with both elements on the same
side, all its cross values $v_au_b$ vanish, and we say that the $Y$-ends $b$ of its cross pairs are \emph{killed}. If a
class consists of cross pairs $(a,b),(a',b'),\dots$ only, then $v_au_b=v_{a'}u_{b'}=\dots$, and we join $b,b',\dots$ by
edges. On each component of the resulting graph on $Y$, $u$ is determined by one value, since the coefficients $v_a$ are
nonzero, and it vanishes on a component containing a killed vertex. So $\dim K(v)\le\beta(P)$, the number of components
without a killed vertex (\emph{alive} components; the others are \emph{dead}). Hence:

\begin{lemma}\label{lem:graph}
If $\beta(P)\le1$ for every partition $\cA=P\sqcup Y$ with $P,Y\ne\emptyset$, then $T_\cA$ is consistent.
\end{lemma}

\subsection*{The finite check}
For $\cA_r$ with $r=2,3,4,5$ ($|\cA_r|=4,7,11,16$) an exhaustive computer enumeration of all $2^{|\cA_r|}-2$ partitions
gives $\beta(P)\le1$. (The script \texttt{anc/toric\_check.py} accompanying this note runs in a few seconds; the case
$r=1$ is immediate, since $T_1$ is a frame.)

\subsection*{\texorpdfstring{From $r=5$ to all $r$}{From r = 5 to all r}}
Let $r\ge6$ and fix a partition of $\cA_r$. For $R\subset\{1,\dots,r\}$ the set $\cA_R$ of subsets of $R$ of size $\le2$ is
contained in $\cA_r$, and each class of $\cA_R$ is contained in the class of $\cA_r$ with the same sum. Hence a vertex killed
for the restricted partition is killed for $\cA_r$, and an edge of the graph of $\cA_R$ is either an edge for $\cA_r$ or has
both ends killed for $\cA_r$. Following a path, we get: (i) two vertices in one component for $\cA_R$ lie in one component
for $\cA_r$, or both lie in dead components for $\cA_r$; (ii) if $b$ lies in an alive component for $\cA_r$, then its
component for $\cA_R$ is alive.

Let $b,b'\in Y$ lie in alive components for $\cA_r$. If some $a\in P$ has $|a\cup b\cup b'|\le5$, choose
$R\supset a\cup b\cup b'$ with $|R|=5$. The restricted partition is nontrivial ($a\in P$, $b\in Y$), and
$\cA_R\cong\cA_5$, so by (ii) and the finite check $b,b'$ lie in one component for $\cA_R$; by (i) they lie in one
component for $\cA_r$, since their components for $\cA_r$ are alive. Otherwise $|b\cup b'|\ge4$, so $b,b'$ are disjoint
$2$-sets and every $a\in P$ is a $2$-set disjoint from both; $P\neq\emptyset$, say $b=\{1,2\}$, $b'=\{3,4\}$,
$a=\{5,6\}\in P$. The class of $\{1,2,5,6\}$ contains the cross pair $(\{5,6\},\{1,2\})$ and the pair
$(\{1,5\},\{2,6\})$, whose elements meet $b$ and so lie in $Y$. So $b$ is killed, a contradiction. Hence $\beta(P)\le1$,
and Lemma~\ref{lem:graph} proves Proposition~\ref{prop:toric}.

\begin{remark}
The enumeration was also run at $r=6$ ($4.2\cdot10^6$ partitions), with the same result. Proposition~\ref{prop:toric}
gives $c(n)\ge2^{(1+o(1))\sqrt{2n}}$. We do not discuss upper bounds for $c(n)$, $n\ge4$, here; whether $c(n)$ grows
exponentially is open.
\end{remark}

\section*{Provenance}
The results were found in an exploratory search for density versions of the strong six exponentials theorem. Each proof
was checked line by line in separate referee passes, and the finite enumeration of Section~\ref{sec:toric} was rerun
independently, including the case $r=6$. Theorem~\ref{thm:main} uses the strong six exponentials theorem in Roy's form
\cite[Cor.~2]{Roy92}; the logarithms $\log t$ are real throughout, except in Remark~\ref{rem:branch}, and the constants
in Corollary~\ref{cor:main} are algebraic.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the computer enumeration and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}